\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15586A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={The Price of a Key: Which Reifications Keep the Resting Energy of a Layout?}]{hyperref}
\newcommand{\R}{\mathbb R}

\newcommand{\abs}[1]{\left\lVert#1\right\rVert}
\newcommand{\Emin}{E}
\newcommand{\Eoff}{E_{\mathrm{off}}}
\graphicspath{{figures/}}
\pdftrailerid{}
\newtheoremstyle{plainer}{6pt}{4pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{plainer}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{The Price of a Key\\[6pt]\large Which reifications keep the resting energy of a layout?}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent A link in a database can be turned into a row of its own, or \emph{reified}. When does a layout of the data keep its least energy? We study this in a model in which every row has a copy on a shell around each thing that it names. If the rest of the network may be anything, the energy is kept only if every new thing that carries a force sits at one of the two ends of the old link. A key of a table has a \emph{price}: the energy that is released when its pull is switched off. Nothing put between the rows and the things that they name can release more, and turning the links of the key into rows releases exactly this much if there is room for them. Some tables have no prices. If no two rows agree on two keys, and everything that several rows name is named by at least $m$ rows, then $m+1$ keys never get in each other's way, provided that the shells do not give way too much, as with the settings of our program. With $m+2$ keys they can, if there is an affine plane with $m+1$ points on a line and the shells are stiff enough. We also look at sixteen small databases.
\end{abstract}

\section{Turning a link into a row}

A dispatcher keeps a table of visits. Each visit names a well and a van. One day somebody wants to write down who opened the gate at the well. This belongs neither to the visit nor to the well, but to the link between the two. So the link becomes a row of its own. The visit now names a \emph{stop}, and the stop names the well. This step is called \emph{reification}. The visits themselves came about in this way. A van goes to many wells, and a well sees many vans. Once such a meeting has a date and a purpose, it needs a row.

No fact is lost in this step, but the shape of the data changes. This paper asks when a layout of the data feels the change.

We use a layout method called quantum clone radial shells, or QCRS \cite{Primer}. (The word \emph{quantum} is a picture for a row that is in several places at once. No physics is meant.) A row gets one point for everything that it names, a \emph{clone}. The clone is drawn to a set distance from the thing that is named. So the clones around a thing sit on a \emph{shell}, and there they push each other apart. The clones of one row are drawn together. When everything has come to rest, some energy is left, and it tells how much the parts of the data are at odds \cite{Table}.

In general a reification changes this resting energy, and this is a part of the point. If it never did, the layout could not tell one design of a database from another. We ask for the exceptions. Here are the answers.

\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{One link in any network} (Section~\ref{any}). Here we look at links without a push. Pull on a chain of two links, and it holds. Push on it, and it folds, because the joint can move to the side (Figure~\ref{links}). A single link does not fold. If the rest of the network may be anything, the energy stays the same only if every new thing that carries a force sits at one of the two ends of the old link. Nothing cleverer works, however many new things and links one adds.
\item \textbf{One link in a given network} (Section~\ref{given}). Here it depends on the strain. A stretched link can become two pieces that are together as long. A squeezed link can become two pieces whose lengths differ by as much.
\item \textbf{A key of a table} (Section~\ref{keys}). Switch off the pull of the key, let everything settle, and see how far the energy falls. This is the price of the key. No reification of the key can release more, and opening the key releases exactly this much if there is room for the new rows.
\item \textbf{A row with three keys} (Section~\ref{three}). It is not a sum of pairs of the things that it names. But with one more thing, a dot for the row itself, pairs are enough.
\item \textbf{Tables without prices} (Section~\ref{norep}). If two rows agree on two keys, the shells around the two things are at odds if they ask for different distances of the two rows. With the settings of our program they do if different numbers of rows are around them. If no two rows do, it is a question of numbers: how many keys there are, and how many rows name the same thing.
\end{itemize}

Section~\ref{data} looks at sixteen small databases, and Section~\ref{known} says what is known and what is open. The proofs are in Appendix~\ref{proofs}.

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{links}
\caption{Left: a link and three ways to put something new into it, at rest and with the two ends pushed together. Right: the least energy at each distance of the two ends. Whatever has the black curve feels like the old link to everything around it. Two links of half the length only do so when they are pulled. Two links of full length have no strain at all up to twice the length.}\label{links}\end{figure}

\section{The layout}\label{layout}

\paragraph{Things and links.} There are finitely many \emph{things}. A \emph{link} $i$ goes from a thing $p(i)$, the \emph{row} of the link, to another thing $s(i)$, which this row \emph{names}. Every link also has a label, its \emph{key}. In a database all things are rows of tables, the links are the cells that point to another row, and the key is the column that holds the cell, such as ``the well of a visit''. A row may have several links with the same key. Then the key has \emph{several values} in this row. Two rows \emph{agree on} a key if they name the same thing with it. A value without a table of its own, such as the name of a yard, is a thing that names nothing. No thing names itself.

Every link has one point $x_i$, its clone, and it has a weight $w_i>0$, a radius $R_i\ge0$ and a stiffness $g_i>0$. The \emph{center} $c_a$ of a thing $a$ is the weighted mean of its own clones, that is, of the clones of the links whose row it is. If it has none, $c_a$ is a free point. The energy of a layout is
\begin{equation}\label{E}
\frac k2\sum_iw_i\abs{x_i-c_{p(i)}}^2+\sum_i\frac{g_i}2\bigl(\abs{x_i-c_{s(i)}}-R_i\bigr)^2+\sum_{\text{shells}}\;\sum_{i<j}\varphi_n\bigl(\abs{x_i-x_j}^2\bigr).
\end{equation}
The three parts are the \emph{pull}, the \emph{stretch} and the \emph{push}. A shell consists of all links that name the same thing with the same key, and $n$ is their number. The function $\varphi_n$ of the squared distance is continuous and convex, it never rises, and it is never negative. It may be zero. Our program uses $k=1$, $w_i=1$, $R_i=1$, $g_i=20$ and $\varphi_n(q)=b_n/\sqrt{q+0.01}$ with $b_n=0.05\min(1,12/n)$. We refer to these as \emph{our numbers}. The radius of a shell is also called a \emph{step}.

\paragraph{The lowest energy.} The lowest energy of a network is the minimum of \eqref{E} over all layouts in all dimensions. With $N$ points, $N-1$ dimensions are enough. There always is a best layout, because pulls and shells keep the points of a connected network together. If a statement holds in every single dimension, we say so.

We use one formula all the time. Let a clone $x$ be drawn to a point $c$ with strength $a$ and lie on a shell around $s$ with stiffness $b$ and radius $R$. If $x$ is in its best place, the two springs act like one:
\begin{equation}\label{series}
\min_x\Bigl[\frac a2\abs{x-c}^2+\frac b2\bigl(\abs{x-s}-R\bigr)^2\Bigr]=\frac12\,\frac{ab}{a+b}\,\bigl(\abs{c-s}-R\bigr)^2 .
\end{equation}

\begin{lemma}\label{convex}
As a function of the matrix of inner products of all points, the energy is convex. In all best layouts of a network, a clone $x_i$ with $R_i>0$ has the same distance $l_i$ from the center of the thing that it names.
\end{lemma}
\begin{proof}
Squared distances are linear in the inner products. The pull is a sum of squared distances. The stretch is $\frac{g_i}2(q-2R_i\sqrt q+R_i^2)$, which is convex in the squared distance $q$, and strictly convex if $R_i>0$. The push is convex in $q$. In enough dimensions every positive semidefinite matrix belongs to a layout. So the mean of two best matrices is again a best one, and then the strictly convex terms are equal in both.
\end{proof}

\paragraph{Shells alone.} Take a shell with $n$ clones that no row pulls on, all with radius $R>0$ and stiffness $g$, and let $\varphi_n$ be strictly convex and strictly falling. Let $F(n)$ be its lowest energy. The best layout is known.

\begin{lemma}[{\cite[Lemma~8]{Table}}]\label{alone}
For $n\ge2$ the clones of a best shell are the corners of a regular simplex, and the thing that they name is in its middle.
\end{lemma}
\begin{proof}
Let $\rho^2$ be the mean of the squared distances of the clones from the thing. The stretch of a clone is a convex function of its squared distance, so the stretch of the shell is at least $\frac{ng}2(\rho-R)^2$. The mean of the squared distances of all pairs is at most $\frac{2n}{n-1}\rho^2$, with equality only if the thing is in the middle of its clones. Since $\varphi_n$ is convex and falls, the push is at least $\frac{n(n-1)}2\varphi_n\bigl(\frac{2n}{n-1}\rho^2\bigr)$. A regular simplex with radius $\rho$ reaches both bounds. Since $\varphi_n$ is strictly convex and falls strictly, nothing else reaches the second one. Both bounds together are a strictly convex function of $\rho^2$, so there is one best $\rho$.
\end{proof}

We write $l_n$ for the radius of this simplex and $e_n=l_n\sqrt{2n/(n-1)}$ for its side, and $l_1=R$. With our numbers $l_n$ grows from $1.0006$ for two rows to about $1.0103$ for very many, and $e_n$ falls from $2.0012$ to about $1.4288$. So two rows that are alone around a thing want to be two steps apart, and rows that share a thing with many others less than one and a half.

Let all links of a database have the same radius and the same stiffness, with a push as in Lemma~\ref{alone}. Then its lowest energy is at least the sum of $F(n)$ over all its shells. We call the difference its \emph{conflict}, as in \cite{Table}. The conflict is zero exactly if there is a layout in which every clone lies at the center of its row and every shell has its best form.

\section{A link in any network}\label{any}

Take a link from the row $A$ to the thing $S$, with clone $x$, radius $R$ and stiffness $g$. To \emph{reify} the link means the following. The clone $x$ keeps its weight and its place in the mean of $A$, but it leaves the shell of $S$ and goes to the shell of a new thing. New links are added, whose rows are new things and which name new things or $S$. All other links stay as they are. We suppose for now that there is no push on the shell of $S$ and on the shells of the new things.

What the rest of the network feels of the new part is one function. Let $f(t)$ be the lowest energy of the new links if $x$ and $c_S$ are held at distance $t$. (It includes the new shell of $x$, but not the pull between $x$ and $A$.) For the old link this function was $\frac g2(t-R)^2$. When we say \emph{every network}, the other links may have any radii, weights and stiffnesses.

To say which reifications work we read the new part as an electrical circuit. From every clone, $x$ included, a wire with conductance $g_i$ leads to the center of the thing on whose shell it is. From every new clone another wire, with conductance $kw_i$, leads to the center of its own thing. Put the voltage $1$ at $x$ and $0$ at $c_S$, and let the current settle: the voltages make the sum of conductance times squared difference of voltages as small as possible, where the voltage of a center is always the weighted mean of the voltages of its clones. To the \emph{end at $x$} we count $x$ and all points that pulls and shells of radius $0$ connect with it. The \emph{end at $c_S$} is defined in the same way.

\begin{theorem}\label{every}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] The lowest energy stays the same in every network that contains the link if and only if $f(t)=\frac g2(t-R)^2$ for all $t\ge0$.
\item[(b)] If this is so, the conductance of the whole new part is $g$, and every wire that carries current is of one of two kinds. Either it is a pull or a shell of radius $0$ inside one of the two ends, or it is a shell of radius $R$ that leads from the end at $x$ to the end at $c_S$, and the current in it flows from the end at $x$ to the end at $c_S$.
\item[(c)] Conversely, let $R>0$, let the two ends have no point in common, let the conductance be $g$, and let all wires of the new part be of these two kinds, with current in the right direction or without current. Suppose that every new thing has at most one clone or has nobody on its shells. Then $f(t)=\frac g2(t-R)^2$ for all $t\ge0$, in every dimension.
\item[(d)] If all new radii are positive, the lowest energy changes in some network. If all new radii are $R>0$, then $f(t)=0$ for $0\le t\le2R$. So the lowest energy falls in every network that has a best layout in which the old link has a length of at most $2R$ other than $R$.
\end{enumerate}
\end{theorem}

The simplest case of (c) has one new thing $L$. Either $x$ is on the shell of $L$ with radius $0$, and $L$ is on the shell of $S$ with radius $R$. Then $L$ is a double of the row. Or it is the other way around, and $L$ is a double of the thing. In both cases the stiffnesses have to satisfy $1/g_1+1/g_2=1/g$. With such a double everything else is kept as well: the best places of all old things, their distances, and how far the clones of a row are apart.

Why must a new thing stay at an end? A joint in the middle carries a force when the link is squeezed, and then it can escape to the side. In a space with enough dimensions there always is one more direction for that, whatever braces hold the joint in the others. Part (d) says what happens in the model of \cite{Primer}, where all links have the same radius. There the new part has slack. It costs nothing as long as its ends are at most two radii apart.

The condition on the clones in (c) is needed. Let $x$ be on the shell of $L$ with radius $0$, and let $L$ have two clones on the shell of $S$, for two different keys. If $x$ is pressed toward $S$, the two clones move apart sideways, to opposite sides of $S$, and the energy is lower than that of one link. With our numbers, and with stiff links that together have the stiffness of the old one, it is a tenth of it at $t=0$.

\paragraph{With the push.} If there is a push on the shell of $S$, a double of the row can take over, if the weight is adjusted.

\begin{proposition}\label{withpush}
Suppose that nobody names $A$, and that $kw<g$. Put $L$ in the place of $x$ on the shell of $S$, with the same radius, stiffness and push. Put $A$ on the shell of $L$ with radius $0$, stiffness $g$ and the weight $w'=wg/(g-kw)$. Once the new clone of $A$ is in its best place, the energy depends on all other points as before, in every dimension.
\end{proposition}

With our numbers $w'=20/19$.

\paragraph{In a fixed dimension.} If the layout has to stay in the plane, a joint in the middle can be braced from two sides, as in a bridge. So Theorem~\ref{every}(b) does not hold there.

\begin{proposition}\label{frame}
For every $D\ge2$ and every $R>0$ there is a reification that keeps the lowest energy of every network in $\R^D$, although current flows through a new thing that is halfway between the two ends when the link is at rest. In $\R^{D+1}$ it does not keep the energy of every network.
\end{proposition}

\section{A link in a given network}\label{given}

In a given network the links have certain lengths at rest, by Lemma~\ref{convex}, and it is enough that the new parts can carry the strain that is there. We look at \emph{chains}: $x_i$ goes to the shell of a new thing, with radius $r_1$, and this thing goes to the old shell, with radius $r_2$. Both links have the stiffness $2g_i$, and then the chain is as stiff as the old link.

\begin{theorem}\label{strain}
Suppose that there is no push on the shells of the links that are to be replaced, that these have positive radii, and that the lowest energy is taken over all dimensions. Replace some links by chains with $\lvert r_1-r_2\rvert\le R_i\le r_1+r_2$. Then the lowest energy does not rise. It stays the same if and only if every replaced link is of one of these kinds:
\begin{itemize}\setlength{\itemsep}{0pt}
\item it is at rest, that is, $l_i=R_i$,
\item it is stretched, that is, $l_i>R_i$, and $r_1+r_2=R_i$,
\item it is squeezed, that is, $l_i<R_i$, and $\lvert r_1-r_2\rvert=R_i$.
\end{itemize}
\end{theorem}

This is a relative of a principle for frameworks of bars, cables and struts \cite{RothWhiteley,Connelly}: a bar under tension can be replaced by a cable, and a bar under pressure by a strut. In our setting a chain of two halves is a cable, and a chain whose pieces differ by $R_i$ is a strut. If a link is under strain and its chain cannot carry it, the energy falls.

\section{The price of a key}\label{keys}

Now we turn all links of a key into rows, with the push. Let $K$ be a set of links, for example a key of a table. To \emph{switch off the pull} of $K$ means: the clones of $K$ stay on their shells, with their push, but they belong to nobody any more. The center of a row of $K$ is then a free point. The other clones of this row are drawn to it, and the rows that name it keep their shells around it. (If nobody names the row, its best place is the mean of its other clones.) Let $\Emin$ be the lowest energy of the network and $\Eoff$ the lowest energy without the pull of $K$. The \emph{price} of $K$ is $\Emin-\Eoff$.

To \emph{open} $K$ means: every link of $K$ gets a new row, whose clone takes the place of the old clone on the shell. The new row is linked to the old one with radius $r$, in one of two ways. Either the old row names the new row (a \emph{chain}), or the new row names the old one (a \emph{table of links}, as a junction table in a database). We use the second way only if every row has at most one link in $K$.

\begin{theorem}\label{price}
The following holds in every single dimension, with the lowest energies in this dimension, and also over all dimensions.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] The price of $K$ is at least the pull of $K$ in any best layout. Replace the links of $K$ by anything of the following kind: any new things, and any new links whose rows are new things or rows of $K$ and which may name anything, as long as every link of $K$ leaves one clone on its old shell, with the same radius and stiffness, and the push between old clones does not get weaker on any shell. Then the lowest energy is at least $\Eoff$.
\item[(b)] Let nobody name the rows of $K$, and open $K$. The lowest energy is then $\Eoff$ if and only if there is \emph{room}: some best layout without the pull of $K$ has every clone of $K$ at distance $r$ from the center of its row. (If the row has no other links, its center may be any point.) Without room it is higher.
\item[(c)] So if nobody names the rows of $K$ and there is room, opening $K$ releases exactly the price, and it keeps the energy exactly if the price is $0$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{price}
\caption{Three visits with the same van, two of them to the same well. Left: around the van two visits want to be $1.73$ apart, and around the well $2$. Both shells give way, and each of the two visits is torn between its two clones. Middle: without the pull of the well, both shells are at rest. The open circles belong to nobody. Right: the key to the well is opened. Each stop is one step away from its visit, and nothing is under strain. (For the picture on the left the pull is twenty times weaker than in our program, so that the tears can be seen. The numbers are those of the program.)}\label{pricefig}\end{figure}

Figure~\ref{pricefig} shows an example. Its price is $0.0022$. The pull of the key in the best layout is only $0.0002$, because the shells have already given way. So the pull by itself says little about what can be gained.

The new rows stay on the old shells, with the same push. This is why merging equal new rows is another matter. It leaves fewer clones on the shells of the key, and the energy can fall much further. That is what the steps toward a normal form do \cite{Table}. The price only counts what comes from taking the key apart.

\paragraph{When is there room?} Take a thing that only this key names, and the rows that name it. Without the pull of the key, the clones on its shell are the corners of a regular simplex, by Lemma~\ref{alone}, and this simplex can be anywhere and can be turned in any way. There is room if it can be put somewhere so that every corner is one step away from its own row. We can relax this a little.

\begin{theorem}\label{room}
Take the lowest energies over all dimensions. Let $K$ be one key of a table whose rows nobody names, with at most one link for each row, and let all its links have the same radius $R>0$ and the same stiffness. Let the push be as in Lemma~\ref{alone}, and suppose that the things that $K$ names have no other links. Let $r\le l_n$ for the numbers $n\ge2$ of rows on the shells of $K$. Then there is room if and only if some best layout of the rest of the network passes the following test at every thing that $K$ names, where $c_1,\dots,c_n$ are the centers of its rows: if $n\ge2$, some regular simplex with $n$ corners and radius $l_n$ has every corner $x_i$ at a distance of \emph{at most} $r$ from $c_i$. If the test is passed, then for every such thing with $n\ge2$ rows
\begin{itemize}\setlength{\itemsep}{0pt}
\item $\abs{c_i-c_j}\le2r+e_n$ for any two of the rows, and
\item the root mean square distance of the $c_i$ from their mean is between $l_n-r$ and $l_n+r$.
\end{itemize}
The price of $K$ is $0$ if and only if some best layout of the rest passes the test with $r=0$.
\end{theorem}

So the rows have to be spread out about as evenly as the corners of the simplex, each off by at most one step. If all rows of a thing sit in one spot, there is no room for $r=R$, because the push makes the shell a little wider than one step.

There is a simple reason why room can be missing, and we will meet it in Section~\ref{data}. Suppose that a table links the same two things several times. The clones of its rows surround each of the two things evenly. So the middle of the clones around the one is the one itself, and likewise for the other. Then the new links between them have to be as long, on average, as the distance of the two things.

\begin{proposition}\label{several}
Take the lowest energies over all dimensions. Let $K$ be one of the two keys of a table whose rows have only these two links and are named by nobody. Let both keys have the same radius $R>0$, the same stiffness and a push as in Lemma~\ref{alone}, and let the things that they name have any other links. Suppose that $m\ge1$ rows name $S$ with the key $K$ and $T$ with the other key, that $n_S$ rows name $S$ with $K$, and that $n_T$ rows name $T$ with the other key. Let $l_S$ and $l_T$ be the common distances of the clones on these two shells from $c_S$ and $c_T$ in a best layout without the pull of $K$. If this layout has room for new rows at distance $r$, then
\[
\abs{c_S-c_T}\le r+f_S+f_T,\qquad f=l\,\sqrt{\frac{n-m}{m(n-1)}}\quad\text{for each of the two shells, and $f=l$ if $n=1$.}
\]
If the $m$ rows are the only ones at $S$ and at $T$, and $m\ge2$, this says $\abs{c_S-c_T}\le r$.
\end{proposition}

\paragraph{Rows that others name.} If the rows of $K$ are named themselves, Theorem~\ref{price}(a) still holds, but opening may not reach $\Eoff$, and it can also raise the energy \cite{Table}. And if a row has several links in $K$, a table of links would put several clones on one shell around this row. Their push costs energy, and in our examples it costs far more than the price.

\section{Rows with three keys}\label{three}

A row with two keys is a spring between two things. Is a row with three keys a sum of three springs? If all radii are $0$, it is. This is the star--mesh transform of electrical engineers, and it is behind the comparison of two common ways to turn a hypergraph into a graph \cite{ABB}. With a positive radius it is not so.

\begin{proposition}\label{rows}
Let a row that nobody names have $n\ge3$ links, all with the same radius $R$ and without push, to things that are held at the places $c_1,\dots,c_n$ in the plane or in a space of higher dimension. Let $e(c_1,\dots,c_n)$ be the least energy of the row, and put $\kappa_i=kw_ig_i/(kw_i+g_i)$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If $R=0$, then $e$ is the sum of $\frac{\kappa_i\kappa_j}{2\sum\kappa}\abs{c_i-c_j}^2$ over all pairs.
\item[(b)] If $R>0$, then $e$ is not a sum of functions of the distances $\abs{c_i-c_j}$. In particular it is not the energy of any set of rows with two keys that name only these things, if there is no push between them.
\item[(c)] Let $H$ be a new thing that names nothing. For every $i$ add a row with two links that names the $i$-th thing with radius $R$ and $H$ with radius $0$, and whose two links together have the stiffness $\kappa_i$. Let there be no push around $H$, for example because each of these rows names $H$ with a key of its own. If $H$ is in its best place, these rows have the energy $e$, for all places of the things.
\end{enumerate}
\end{proposition}

The new thing $H$ is nothing but a dot for the old row. So springs between the old things alone cannot replace a row with three keys, but springs with one more dot can, if there are links of two lengths and no push around the dot. If all links have the same radius $R$, this does not work, because a row with two such links costs nothing as long as its two things are at most $2R$ apart.

\section{Tables without prices}\label{norep}

\paragraph{With repetition.} When is the conflict of a database zero? Two rows \emph{agree in two places} if they name the same two things, each with the same key. (The two keys may be one key with several values.) The shells are at odds if two rows agree in two places and the two shells ask for different distances. With our numbers this is so if different numbers of rows meet there. For a table with two keys this is in \cite{Table}. It holds in any database, whatever other links there are.

\begin{proposition}\label{repeat}
Suppose that two rows agree in two places, at $S$ and at $T$. Let the two shells be as in Lemma~\ref{alone}, with the same radius and the same stiffness, and with $n_S$ and $n_T$ clones. If $e_{n_S}\ne e_{n_T}$, there is a conflict.
\end{proposition}
\begin{proof}
Without a conflict all clones of a row are at one place and both shells have their best form. Then the distance of the two rows is $e_{n_S}$ and also $e_{n_T}$.
\end{proof}

\paragraph{Without repetition.} Now take one table whose rows nobody names. Each row names at most one thing with each key, and it may leave keys empty. Each thing is named with one key only, and it names nothing. All links have the same radius $R>0$ and the same stiffness, and the push is as in Lemma~\ref{alone}. We say that a row \emph{shares} a thing if another row names it, too. Suppose that no two rows agree on two keys. Then every pair of rows is asked for at most one distance, and it is a question of numbers whether all these distances can be had at the same time. The answer depends on the smallest number $m\ge2$ of rows around a shared thing. We assume that, for this $m$,
\begin{equation}\label{radii}
l_m\le l_n\quad\text{and}\quad l_n^2\le\Bigl(1+\frac1m-\frac1n\Bigr)\,l_m^2\qquad\text{for all }n>m .
\end{equation}
This is clear if the shells are rigid, that is, if $g$ is infinite and all $l_n$ are $R$. It also holds with our numbers, for every $m$ (Appendix~\ref{proofs}).

\begin{theorem}\label{keysthm}
Suppose that no two rows agree on two keys, that every shared thing is named by at least $m\ge2$ rows, and that \eqref{radii} holds for this $m$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If every row shares at most $m+1$ things, there is no conflict, and no key has a price.
\item[(b)] Suppose that there is an affine plane with $m+1$ points on every line, for example because $m+1$ is a power of a prime. Let $N>m$ be so large that
\begin{equation}\label{big}
l_N^2\,\frac N{N-1}<\frac{2m^2}{2m^2-1}\;l_m^2 .
\end{equation}
Then there is a table with $m+2$ keys in which no two rows agree on two keys and every shared thing is named by $m$ or by $N$ rows, and which has a conflict. All its keys have the same price, the whole conflict.
\end{enumerate}
\end{theorem}

For rigid shells every $N>2m^2$ satisfies \eqref{big}. With our numbers there is such an $N$ if $m$ is one of the numbers $2$ to $6$ or $11$ to $16$. For all other $m$ our shells give way too much for this simple count (Appendix~\ref{proofs}). Planes with $m+1$ points on a line are known for $m=2$, $3$, $4$, $6$, $12$, $15$ and $16$ among these, and there the smallest $N$ are $9$, $26$, $63$, $693$, $940$, $3716$ and $8625$. The condition \eqref{big} is enough for a conflict, but it is not necessary.

So three keys never get in each other's way in a table without repetition. If everything that is shared is shared by at least three rows, four keys do not, and so on. This is easy to understand. Put all rows at the same distance from one middle point. Every shared thing asks for certain distances between its rows. This uses up a part of the squared distance of each row from the middle point, and the part is never more than $1/(m+1)$ of it. So there is enough for $m+1$ things. If all shared things are named by the same number of rows, any number of keys will do: all distances that are asked for are equal, and the rows can be the corners of one regular simplex.

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{groups}
\caption{Left: the six rows for $m=2$. Two rows that are alone around a thing (thick lines) want to be $2R$ apart, all others about $\sqrt2\,R$. The squared distances inside the two groups would add up to about $4\cdot4+2\cdot2=20$, those between the groups to about $9\cdot2=18$. But the first sum can never be larger than the second. Right: the rows for $m=4$ are sixteen minus two points on four lines of a plane with five points on every line. The things are the lines, and the keys are the six directions. The broken line is one line of the plane, which leaves the picture on one side and comes back on the other.}\label{groups}\end{figure}

Why it can fail with one more key is seen best for $m=2$ (Figure~\ref{groups}). There are six rows and four keys, and any two of the rows agree on exactly one key:
\begin{center}\small
\begin{tabular}{@{}lcccc@{\qquad\qquad}lcccc@{}}\toprule
\multicolumn{5}{@{}l}{first group}&\multicolumn{5}{@{}l}{second group}\\\midrule
row 1&$a$&$c$&$e$&$g$&row 4&$b$&$d$&$e$&$h$\\
row 2&$x$&$c$&$f$&$h$&row 5&$x$&$d$&$k$&$g$\\
row 3&$a$&$y$&$k$&$h$&row 6&$b$&$y$&$f$&$g$\\
\bottomrule\end{tabular}
\end{center}
The things $a$, $b$, $c$ and $d$ keep their two rows. The other seven get more rows, which name nothing else, until each has $N$ rows. For any points whatsoever, the squared distances within two groups of equal size add up to at most as much as the squared distances between the groups. This is where the shells ask for too much. With $N=9$ the table has $53$ rows. With a finer count, in which the rows 1 and 4 get a weight of their own, $N=8$ is enough, which gives a table with $46$ rows. Its conflict is small, $0.000015$, but it is there.

\paragraph{Tables that name each other's rows.} The things in Theorem~\ref{keysthm} name nothing. If they do, two keys can already be too many. Let two actors play together in $N\ge3$ films, let two of these films be the only comedies, and let that be all. For every actor in every film there is one row, an \emph{appearance}. No appearance is listed twice and no film has two kinds, so no table repeats anything. But a film lies in the middle of its two appearances (Figure~\ref{films}). So the way from the one comedy to the other is the mean of two ways, one for each actor, from the appearance in the one film to the appearance in the other. The appearances of one actor are $e_N<e_2$ apart. So the two comedies are at most $e_N$ apart, and around their kind they want to be $e_2$ apart.

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{films}
\caption{Three films with the same two actors. The shells of the actors and of the films are at rest. The two comedies are as far apart as two appearances around one actor, $1.73$. But they are alone around ``comedy'', where they want to be $2$ apart.}\label{films}\end{figure}

\begin{proposition}\label{hang}
Let the shells below be as in Lemma~\ref{alone}, all with the same radius and the same stiffness, and let $e_n$ fall strictly as $n$ grows, as it does with our numbers. Suppose that two things lie on one shell with $n$ clones. For some key, let both be named by the same number of rows, at least two, and let these rows be paired off, each row of the one thing with one row of the other, so that the two rows of each pair are together on another shell with more than $n$ clones. Then there is a conflict.

In the example with the films, if \eqref{radii} holds for $m=2$, each of the three keys (film, actor and kind) has a price, and each price is the whole conflict.
\end{proposition}

With our numbers it is $0.0004$ for three films. In a sense the two comedies do repeat something: they are of the same kind and have the same cast.

\section{Sixteen small databases}\label{data}

What do small tables look like? Thirteen of the databases in Table~\ref{dbs} are those of \cite{Table}. We add the clock in our cells, taken from Reactome \cite{Reactome}, a creased sheet of paper with $24$ triangles, each with its three corners, and the faces of the pieces of a Pyraminx, a pyramid puzzle, each with its three corners. Ten of the sixteen hold facts from public sources or textbooks. Four are made up or are tables of our own: the wells and vans, the same visits as one list, the sheet of paper and the Pyraminx. The cells are computed, and one database lists our own papers. The files that come with this paper name all sources and terms. For every database we computed the lowest energy over all dimensions, with our numbers, and for each of its $68$ keys three more: without the pull of the key, and with the key opened in the two ways, with $r=1$. That makes $220$ energies. Each one comes with a lower bound for all layouts in all dimensions (Appendix~\ref{bounds}). For $213$ of them the two agree to one millionth, and for the other seven, all from the music shop, to $0.00005$. These are floating-point numbers, so this section reports numerical findings, not proofs. We say that a key has a price if the lower bound for the database is more than one millionth above the energy found without the pull of the key.

\begin{table}[t]\centering\footnotesize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}llrrrrrrl@{}}\toprule
&&&\multicolumn{2}{c}{in enough dimensions}&&\multicolumn{3}{c}{keys with a price}\\\cmidrule(lr){4-5}\cmidrule(l){7-9}
database & what it holds & links & energy & conflict & keys & simple & highest & which one\\\midrule
sugar & how a cell burns sugar & 167 & 4.59 & 0 & 5 & 0 of 4 & 0 &\\
wells and vans & visits of vans to wells & 227 & 15.05 & 0.0483 & 5 & 2 of 2 & 0.0483 & visit to well, van\\
evenings & women at social events & 178 & 17.07 & 0 & 2 & 0 of 2 & 0 &\\
Hamlet & who speaks in which scene & 234 & 21.33 & 0 & 3 & 0 of 2 & 0 &\\
cells & cells of $\mathrm{Gr}_{\ge0}(2,4)$ & 336 & 24.71 & 0 & 4 & 0 of 4 & 0 &\\
films & casts and categories & 474 & 25.70 & 0 & 3 & 0 of 2 & 0 &\\
orders & a food wholesaler & 486 & 27.19 & 0.0664 & 7 & 0 of 2 & 0.0434 & product to supplier\\
one list of visits & the same visits, one table & 385 & 48.08 & 0.1778 & 5 & 5 of 5 & 0.1250 & visit to well\\
papers & sixty of our own papers & 550 & 49.46 & 0.9345 & 5 & 2 of 2 & 0.9141 & link to paper\\
prizes & Nobel Prizes from 2012 & 689 & 48.35 & 0.0313 & 6 & 2 of 2 & 0.0313 & winner to prize\\
flights & flights of 33 planes & 825 & 131.88 & 1.5107 & 5 & 4 of 4 & 1.4780 & flight to plane\\
racing season & points finishes of 2019 & 840 & 150.18 & 0.0325 & 4 & 4 of 4 & 0.0259 & result to driver\\
music shop & tracks of 38 albums & 1{,}202 & 226.23 & 0.0880 & 4 & 3 of 3 & 0.0771 & track to album\\
\addlinespace
clock & a cell's daily clock & 565 & 23.18 & 0.1979 & 8 & 0 of 1 & 0.1904 & molecule to part\\
sheet of paper & triangles and their corners & 72 & 4.08 & 0.0347 & 1 & & 0.0347 & triangle to corner\\
Pyraminx & faces and their corners & 252 & 46.13 & 0.0074 & 1 & & 0.0074 & face to corner\\
\bottomrule\end{tabular}
\caption{Sixteen small databases. A key is \emph{simple} if no row has more than one value for it and nobody names its rows. ``2 of 2'' means that there are two simple keys and that both have a price. The last two databases have no simple key. ``Highest'' is the highest price of any key, simple or not. (In \emph{orders} the key from a product to its category has the same price as the one to its supplier, and in \emph{prizes} the key from a winner to the country of birth the same as the one to the prize.) The racing season is taken from F1DB by Marcel Overdijk (\url{https://github.com/f1db/f1db}, CC BY 4.0) and reduced to its keys.}\label{dbs}\end{table}

\paragraph{Where there is a conflict.} Eleven of the sixteen databases have one. These are exactly the databases in which some two rows agree in two places. One half of this has a reason. In each of the eleven there are two such rows for which different numbers of rows are around the two things, and then Proposition~\ref{repeat} says that there is a conflict. The other half is an observation. One of the other five, the evenings, is a single table, and Theorem~\ref{keysthm}(a) applies to it. In the other four some tables name each other's rows or the same things, and we have no theorem that says why they are at rest. Proposition~\ref{hang} shows that this is not always so.

\paragraph{Which keys have a price.} Of the $68$ keys, $39$ are simple, and Theorem~\ref{price} says exactly what opening them does. Of these, $22$ have a price. For $20$ of them two rows agree on the key and on another one, and these are all the simple keys for which this happens. The other two are the person and the place of a \emph{post} in the prizes, a row that says where a winner worked. No two posts agree on both. Here the conflict comes from another table, the one of the winners: without the pull of either of its two keys everything is at rest. It happens $17$ times that two or three winners of the same prize were born in the same country. The posts tie the winners to institutions, and the institutions lie around the same countries. So it seems that the posts carry a part of the strain. Their keys have a price, $0.0012$.

\paragraph{In these databases there is nearly always room.} For $37$ of the $39$ simple keys, opening showed no loss. The two exceptions are the two ends of the links between our own papers. Opening either end releases $0.9047$ of its price, $0.9141$. Proposition~\ref{several} shows what is in the way. The $185$ links join only $99$ pairs of papers. In the layout found without the pull of the key, seven pairs are further apart than the bound of the proposition allows, so this layout has no room. No other best layout has room either, because the lower bound for the opened database is $0.0095$ above the energy found without the pull. For example, two papers have two links with each other and none with other papers in the same role. They are $1.50$ apart, and the bound is $1$. If we keep only one link for each pair of papers, opening shows no loss any more.

\paragraph{The pull by itself does not show the price.} For the two keys of the posts the price is $284$ times the pull of the key in the layout found, and for the other $20$ simple keys with a price it is between $3.5$ and $45$ times the pull. For a visit to a well the pull is $0.0028$ and the price $0.0483$. To see what a key costs one has to switch it off and let the layout settle.

\paragraph{Other keys.} Eight keys have several values in one row, such as the inputs of a reaction. Opened by chains, seven of them showed no loss, and the eighth falls short by $0.00005$. A table of links puts all new rows of one old row on one shell, and for seven of the eight keys this makes the energy rise, by up to $8.1$. The other $21$ keys belong to rows that are named themselves. For them the price is only a bound. For $18$ of them, opening by chains showed no shortfall from this bound.

\section{What is known, and what is open}\label{known}

The model, the case of one new thing in Theorem~\ref{every}(c), the fact that a chain costs nothing between $\lvert r_1-r_2\rvert$ and $r_1+r_2$, and the opening of a key that removes all conflict are in \cite{Primer} and \cite{Table}. New here are the condition that is necessary in every network, the bound for a single key, and the number of keys that a table without repetition can have.

For small movements it is known which responses a network of springs can have \cite{GMO}. Theorem~\ref{every} is about movements of any size. We looked for it in the literature on spring networks and tensegrities and did not find it, but our search was short.

Hypergraphs and graphs have been compared in the same spirit for cuts. In general no graph has the same cuts as a given hypergraph \cite{IWW}. Proposition~\ref{rows} is of this kind, for layouts.

In the setting of Section~\ref{norep}, the rows of one table without repetition are the points of what is known in geometry as a partial linear space. Its lines are the sets of rows that name the same shared thing. Whether there are points with given distances for some of the pairs is the completion problem for Euclidean distance matrices \cite{BakonyiJohnson}, and Theorem~\ref{keysthm} is a case of it. The proof of part (a) is a version of a classical argument. Let a graph be made of complete graphs, no two of which share an edge, with at most $k$ of them at every point. Then no eigenvalue of its adjacency matrix is below $-k$ (see for example \cite{Neumaier}). To represent the points by vectors with given inner products is also the idea of \cite{CGSS}. The inequality behind part (b) says that squared Euclidean distances are of negative type, which goes back to Schoenberg \cite{Schoenberg}. See \cite{DezaLaurent} for this and for the case of two groups of equal size.

Several questions are open. If there is no affine plane with $m+1$ points on a line, is $m+1$ still the right number of keys? The first case is $m=5$. How small can a table without repetition be that has a conflict? Ours has $46$ rows, with our numbers. Which condition keeps tables at rest that name each other's rows? Can one see from the tables alone that there is room for the new rows of a key? And what are all the reifications that keep the energy as long as the layout stays in the plane or in space?

\section*{A note on process}\addcontentsline{toc}{section}{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program. The QCRS model, its use for databases, and the question which reifications keep the resting energy are the author's.

The numerical experiments illustrate the statements and enter no proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\appendix
\section{Proofs}\label{proofs}

\subsection*{A link in any network}

\begin{proof}[Proof of Theorem~\ref{every}(a)]
If $f$ is as stated, minimize over the new points first. What remains is the old energy. For the other direction let $T>0$, and take the network that has the link from $A$ to $S$ and $n$ more links from $S$ to $A$, for $n$ different keys, with radius $T$, weight $1/k$ and stiffness $1$. Then $A$ has the single clone $x$, so $c_A=x$. Hold $x$ and $c_S$ at distance $t$. By \eqref{series} each of the $n$ links costs at least $\frac14(t-T)^2$, and at $t=T$ they all cost nothing if the clones of $S$ are together. So the lowest energy after the reification lies between $\min_t\bigl[f(t)+\frac n4(t-T)^2\bigr]$ and $f(T)$. The function $f$ is continuous, because moving $x$ by $\delta$ in a best layout changes only the new shell of $x$, by at most $\sqrt{2g'f(t)}\,\delta+\frac{g'}2\delta^2$, where $g'$ is its stiffness. Since $f$ is also not negative, the lower bound tends to $f(T)$ as $n$ grows. In the same way the lowest energy before the reification tends to $\frac g2(T-R)^2$. If both are equal for all $n$, then $f(T)=\frac g2(T-R)^2$. The case $T=0$ follows by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{every}(b)]
Let $Y$ be a layout of all points of the new part: $x$, $c_S$, the new clones and the free centers of new things. Every wire belongs to a linear form $v$, a clone minus a center, whose coefficients add up to $0$. It has a conductance $\kappa_v$ and a radius $\rho_v$, with $\rho_v=0$ for the pulls, and it costs $\frac{\kappa_v}2(\abs{v(Y)}-\rho_v)^2$. For a function $h$ that gives a number to every point, let $Q(h)=\sum_v\kappa_vv(h)^2$. Let $h$ have the least $Q$ among all functions with $h(x)=1$ and $h(c_S)=0$, and let $C=Q(h)$. This $h$ is the voltage, $C$ is the conductance, and $v$ carries the current $\kappa_vv(h)$. Since $h$ is a minimum, $\sum_v\kappa_vv(h)v(u)=0$ for every $u$ that vanishes at $x$ and $c_S$. So for every function $u$
\begin{equation}\label{current}
\sum_v\kappa_vv(h)\,v(u)=C\,\bigl(u(x)-u(c_S)\bigr).
\end{equation}
This also holds for functions with values in a space, and so for layouts.

\emph{Large distances.} Let $B=\sum_v\kappa_v\rho_v\lvert v(h)\rvert$. Take $x=te$ and $c_S=0$ with a unit vector $e$. The layout $the$ costs $\frac C2t^2-Bt+\frac12\sum\kappa_v\rho_v^2$. Any other layout is $Y=the+Z$, where $Z$ vanishes at $x$ and $c_S$. By \eqref{current}, $\sum\kappa_v\abs{v(Y)}^2=Ct^2+\sum\kappa_v\abs{v(Z)}^2$, and $\abs{v(Y)}\le t\lvert v(h)\rvert+\abs{v(Z)}$. So $Y$ costs at least
\[
\frac C2t^2-Bt+\sum_v\frac{\kappa_v}2\bigl(\abs{v(Z)}-\rho_v\bigr)^2\ge\frac C2t^2-Bt .
\]
Hence $f(t)-\frac C2t^2+Bt$ is bounded. Since $f(t)=\frac g2(t-R)^2$, we get $C=g$ and $B=gR$.

\emph{At rest.} Since $f(R)=0$, there is a layout $Y$ with $\abs{v(Y)}=\rho_v$ for all $v$ and $\abs{x-c_S}=R$. If $R>0$, let $e$ be the direction from $c_S$ to $x$. By \eqref{current}, $gRe=\sum\kappa_vv(h)v(Y)$. The right side has length at most $\sum\kappa_v\lvert v(h)\rvert\rho_v=B=gR$. So there is equality everywhere: if $v(h)\ne0$, then $v(Y)$ is $\rho_ve$ or $-\rho_ve$, with the sign of $v(h)$.

\emph{Slightly closer.} Let $R>0$, take a small $\tau>0$ and $Y'=Y-\tau he$. Then $x$ and $c_S$ are at distance $R-\tau$. A form with $v(h)=0$ costs nothing, as before. For the others the length changes from $\rho_v$ to $\bigl|\rho_v-\tau\lvert v(h)\rvert\bigr|$, so each costs $\frac{\kappa_v}2\tau^2v(h)^2$. The sum is $\frac g2\tau^2=f(R-\tau)$. So $Y'$ is a best layout for this distance. Now let $u$ be a function that vanishes at $x$ and $c_S$ and has $v(u)=0$ for all $v$ with $\rho_v=0$. Move $Y'$ by $\varepsilon u$ in a new direction, orthogonal to all points. A form with $v(h)=0$ and $\rho_v>0$ gets the length $\sqrt{\rho_v^2+\varepsilon^2v(u)^2}$ and costs $O(\varepsilon^4)$. A form with $v(h)\ne0$ and $\rho_v>0$ had the length $\rho_v-\tau\lvert v(h)\rvert$, which was too short, and it becomes longer. So the energy changes by
\[
-\frac{\varepsilon^2}2\,\tau\sum_{v(h)\ne0,\;\rho_v>0}\frac{\kappa_v\lvert v(h)\rvert\,v(u)^2}{\rho_v-\tau\lvert v(h)\rvert}+O(\varepsilon^4).
\]
It cannot fall, so $v(u)=0$ for all forms that carry current.

\emph{The two ends.} Join two points (clones or centers) into one class if a pull or a shell of radius $0$ connects them. All clones of a new thing and its center are then in one class. So a function that is constant on each class respects the means, and it vanishes on all forms with $\rho_v=0$. If it also vanishes at $x$ and $c_S$, the last step says that it is the same at both ends of every form that carries current. Now let $v$ carry current and have $\rho_v>0$. In the layout $Y$ every class is a single point, and the two ends of $v$ are at distance $\rho_v>0$, so they are in different classes. If one of them were in a class without $x$ and $c_S$, the function that is $1$ on this class and $0$ elsewhere would give a contradiction. So one end of $v$ is in the class of $x$ and the other in the class of $c_S$. Therefore $\rho_v=R$, and by the sign found above the current runs from the class of $x$ to that of $c_S$.

It remains to show that no form with $\rho_v=0$ carries current in another class $M$. The forms that connect $M$ with the rest have $\rho_v>0$ and carry no current. Let $u$ be $h$ on $M$ and $0$ elsewhere. By \eqref{current}, $\sum\kappa_vv(h)v(u)=0$. In this sum the forms inside $M$ give $\kappa_vv(h)^2$, and the others give $0$. So $v(h)=0$ inside $M$.

If $R=0$, then $B=0$, so every form that carries current has $\rho_v=0$. By the last argument it lies in the class of $x$ or of $c_S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{every}(c)]
Under the condition on the clones the center of every new thing can be treated as a point of its own. If the thing has one clone, the center is this clone. If nobody is on its shells, the best place for a free center is the mean. So every $v$ is the difference of two points, and the values of $h$ are between $0$ and $1$. Let $X$ be the class of $x$ and $Z$ the class of $c_S$, and let $D=R-t$.

\emph{It costs no more.} Put the points of $X$ at $R+(t-R)h$ and the points of $Z$ at $(t-R)h$ on a line. A form of radius $0$ has the length $\lvert t-R\rvert\lvert v(h)\rvert$. A form from $X$ to $Z$ has the length $R+(t-R)v(h)$, which is not negative, because $0\le v(h)\le1$. So the layout costs $\frac12(t-R)^2Q(h)=\frac g2(t-R)^2$.

\emph{It costs no less for $t\ge R$.} For every $\lambda\ge0$, $\frac\kappa2(\abs v-\rho)^2\ge\lambda(\abs v-\rho)-\frac{\lambda^2}{2\kappa}$. Take $\lambda=(t-R)\kappa_v\lvert v(h)\rvert$. Let $e$ be the direction from $c_S$ to $x$, and use $\abs{v(Y)}\ge\pm v(Y)\cdot e$ with the sign of $v(h)$. By \eqref{current} any layout with $\abs{x-c_S}=t$ costs at least $(t-R)Ct-(t-R)B-\frac12(t-R)^2C$, where $B=\sum\kappa_v\rho_v\lvert v(h)\rvert$ as before. In the layout above for $t=R$, every form that carries current has the length $\rho_v$ and points in the direction of its current. So \eqref{current}, applied to this layout, gives $B=CR$, and the cost is at least $\frac C2(t-R)^2$. (This part uses only that there is such a layout, not where its points are.)

\emph{It costs no less for $t<R$.} Take any layout with $\abs{x-c_S}=t$. For a point $a$ of $X$ let $\eta(a)=D-\abs{a-x}$, and for a point $b$ of $Z$ let $\eta(b)=\abs{b-c_S}$. For a form of radius $0$, $\abs v\ge\lvert v(\eta)\rvert$. For a form from $a$ in $X$ to $b$ in $Z$, $\abs{a-b}\le\abs{a-x}+t+\abs{b-c_S}$, so $R-\abs{a-b}\ge\eta(a)-\eta(b)$, and the form costs at least $\frac\kappa2\max(0,\eta(a)-\eta(b))^2$. So the layout costs at least $\Phi(\eta)$, where $\Phi$ is a convex function of the numbers $\eta$ with $\eta(x)=D$ and $\eta(c_S)=0$. At $\eta=Dh$ all differences from $X$ to $Z$ are at least $0$, so $\Phi$ has there the same derivatives as $\frac12Q$, which are $0$. So $Dh$ is a minimum of $\Phi$, and $\Phi(Dh)=\frac C2D^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{every}(d) and of the example after it]
If all new radii are $R$, put the new things and $c_S$ at the corners of a regular simplex with side $R$, with all clones of each new thing in one place. Then all new links between them have the length $R$, and there is no pull. The clone $x$ has to be at distance $R$ from the center of its new thing $L$ and at distance $t$ from $c_S$, and $L$ and $c_S$ are $R$ apart. In two or more dimensions there is such a point for all $t$ from $0$ to $2R$. So $f(t)=0$. If the old link has such a length $t\ne R$ in a best layout, replacing it saves $\frac g2(t-R)^2$.

Now let the new radii be any positive numbers, and suppose that every network keeps its lowest energy. The only wire at $x$ is its new shell, whose radius is positive. So the class of $x$ in the proof of (b) is $x$ alone. In the same way the class of $c_S$ is $c_S$ alone, because every other point could join it only through a shell of $S$ with radius $0$. A wire that carries current and has a positive radius would have to lead from $x$ to $c_S$. But the only wire at $x$ leads to the center of a new thing. So no such wire carries current, and by (b) nothing does. This contradicts $C=g$.

For the example, let $L$ have the clones $y_1$ and $y_2$ of weight $w$ on the shell of $S$, with stiffness $g_2$ each, and hold $x$ at $c_S$, that is, $t=0$. With $L$ at $c_S$ and $y_1$ and $y_2$ on opposite sides at distance $R$, the energy is $kwR^2$. For a single link it is $\frac g2R^2$. With our numbers the two are $1$ and $10$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{withpush}]
Nobody names $A$, so its center appears only in the pulls of $A$, and we may treat it as a free point $c$. Let $y$ be the place of the only clone of $L$, which is also the center of $L$. The new clone $x'$ of $A$ costs $\frac{kw'}2\abs{x'-c}^2+\frac g2\abs{x'-y}^2$. For the best $x'$ this is $\frac\kappa2\abs{y-c}^2$ with $\kappa=kw'g/(kw'+g)$, and this is $kw$ exactly if $w'=wg/(g-kw)$. So with $y$ in the place of $x$ the energy is the old one, for every position of $c$ and of the other points. The push on the shell of $S$ is the same, because $y$ has taken the place of $x$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{frame}]
Measure all lengths in units of $R$, so that $R=1$.

\emph{The frame.} Take new things $L,P,Q,K$ and $N_1,\dots,N_{D-1}$ and think of them as points. In the reference position $P=e$, $Q=0$, $K=\frac12e$ and $N_i=K+e_i$, where $e,e_1,\dots,e_{D-1}$ are orthogonal unit vectors. Join any two of the points $P,Q,K,N_1,\dots,N_{D-1}$ by a spring whose length is their distance in the reference position. Also join $L$ to $P$ (length $0$, stiffness $a$), $P$ to $S$ (length $1$, stiffness $a$), $L$ to $Q$ ($1$, $a$), $Q$ to $S$ ($0$, $a$), $L$ to $K$ ($\frac12$, $b$) and $K$ to $S$ ($\frac12$, $b$).

These springs can be made of links. Let nobody name $P$, $Q$, $K$ and the $N_i$, so that their centers are free points. By \eqref{series} a link acts like a spring between the center of its row and the thing that it names, and every stiffness is possible. For a spring of length $\rho$ between two of these points take one more new thing $M$, a different one for every spring, on whose shells the one lies with radius $0$ and the other with radius $\rho$, for two different keys, so that there is no push, and both with twice the stiffness. By \eqref{series} again, $M$ gives a spring of length $\rho$.

\emph{The frame between $L$ and $S$.} Let $F(t)$ be the least energy in $\R^D$ if $L$ and $S$ are at distance $t$. If all springs are at rest, then $P=L$ and $Q=S$, so $t=1$, and the points of the frame are in the reference position up to an isometry. So $F(1)=0$ and $F(t)>0$ for $t\ne1$. The voltage is $1$ at $L$, $\frac12$ at all points of the frame and $0$ at $S$, and the conductance is $C'=a+\frac b2$. Let $Y_t$ have the frame in the reference position and $L$ and $S$ on its axis, at distance $\frac t2$ from $K$. This layout costs $\frac{C'}2(t-1)^2$. For $t\ge1$ it is a best one, by the part of the proof of Theorem~\ref{every}(c) for $t\ge R$, because in $Y_1$ all springs that carry current are at rest and point from $S$ to $L$. For $t<1$ close to $1$ it is a best one as well. To see this, look at $t=1$ first. The best layouts there are the images of $Y_1$ under the isometries of $\R^D$ that fix $L$ and $S$. The second derivative of the energy in the direction of a displacement is $0$ only if the displacement is $0$ at $P$ and $Q$ and changes no distance in the frame to first order. The frame contains $D+1$ points in general position, all joined to each other, so such a displacement is an infinitesimal rotation around the axis. Apart from these rotations the best layout is a nondegenerate minimum. Hence for $t$ close to $1$ there is only one layout at rest near it, up to isometries that fix $L$ and $S$. The layout $Y_t$ is at rest, by \eqref{current}, and it is near $Y_1$. For $t$ close to $1$ all best layouts are close to best layouts for $t=1$, because the energy is continuous and bounded layouts have limits. So there is an $\eta>0$ with $F(t)=\frac{C'}2(t-1)^2$ for all $t\ge1-\eta$.

\emph{A soft tie.} Now put $x$ on the shell of $L$ with radius $0$ and stiffness $c$. Then $f(t)$ is the minimum over $s\ge0$ of $\frac c2(t-s)^2+F(s)$, because $\abs{x-L}\ge\lvert t-s\rvert$ if $s$ is the distance of $L$ and $S$, with equality on a line. Let $\mu>0$ be the minimum of $F$ on $[0,1-\eta]$, and choose $c<2\mu$ so small that $C'/(c+C')\ge1-\eta$. Among all $s\ge1-\eta$ the best is $s=(ct+C')/(c+C')$, which is at least $1-\eta$, and it gives $\frac C2(t-1)^2$ with $C=cC'/(c+C')$. For $s<1-\eta$ the cost is not lower: if $t\le1$, it is at least $F(s)\ge\mu>\frac c2\ge\frac C2(t-1)^2$, and if $t>1$, it is at least $\frac c2(t-s)^2\ge\frac C2(t-1)^2$. So $f(t)=\frac C2(t-1)^2$ for all $t\ge0$. Multiply all stiffnesses and all pulls by $g/C$. By Theorem~\ref{every}(a), whose proof works in every dimension, the lowest energy in $\R^D$ stays the same in every network. The part $b/(2C')$ of the current flows through $K$. In $\R^{D+1}$ the point $K$ can move to the side, and by the proof of Theorem~\ref{every}(b) $f(t)$ is lower than $\frac g2(t-1)^2$ for $t<1$ close to $1$.
\end{proof}

\subsection*{A link in a given network}

\begin{proof}[Proof of Theorem~\ref{strain}]
Let $a$ and $b$ be the lengths of the two pieces of a chain whose ends are at distance $t$. In two or more dimensions the new thing can be placed with any $a,b\ge0$ for which $\lvert a-b\rvert\le t\le a+b$, and with no others. The least value of $g_i(a-r_1)^2+g_i(b-r_2)^2$ under this condition is
\[
\psi_i(t)=\frac{g_i}2\operatorname{dist}\bigl(t,[\lvert r_1-r_2\rvert,\,r_1+r_2]\bigr)^2 .
\]
So $\psi_i(t)\le\frac{g_i}2(t-R_i)^2$, and the energy does not rise. If one of the replaced links is of none of the three kinds, $\psi_i(l_i)<\frac{g_i}2(l_i-R_i)^2$, and a best layout of the old network has less energy than before.

Suppose that all replaced links are of these kinds. As a function of $q=t^2$, $\psi_i$ is convex for $q\ge0$ and has a continuous derivative for $q>0$. At $q=l_i^2$ it has the same value and the same derivative as $\frac{g_i}2(\sqrt q-R_i)^2$. (Here $l_i>0$, because the slope of the latter in $q$ is $-\infty$ at $q=0$. If $l_i=R_i$, both derivatives are $0$.) So the new energy is also convex in the matrix of inner products. At a best layout of the old network it changes in every direction at the same rate as the old energy. A convex function on a convex cone has its minimum at a point exactly if it does not fall in any direction that stays in the cone. So the old best layout is a best layout of the new network, with the same energy.
\end{proof}

\subsection*{The price of a key}

\begin{proof}[Proof of Theorem~\ref{price}]
(a) Take a best layout of the network, switch off the pull of $K$, and leave everything where it is. The centers of the rows are one choice of the free centers. So the energy has fallen by the pull of $K$, and $\Eoff$ is at most this. For the second part, let anything be put between the rows and the shells of $K$, and take a best layout. The centers of all old things except the rows of $K$ are still the means of the same clones, and the centers of the rows of $K$ are again one choice of free centers. The energy consists of the stretch and the push of the old network, of the pulls outside $K$, and of further terms that are not negative. So it is at least $\Eoff$.

(b) By (a) the opened network has at least the energy $\Eoff$. It has exactly this energy if and only if it has a layout in which the further terms are all $0$ and the rest is a best layout without the pull of $K$. For a chain the further terms are the pull on the clone $x'$ of the row $a$ and the shell of the new row, whose center is its only clone $y$. They are $0$ exactly if $x'=c_a$ and $\abs{c_a-y}=r$. Since nobody names $a$, its best free center is the mean of its clones outside $K$, and with $x'=c_a$ this is also the mean of all its clones. For a table of links the new row has the clone $y$ on the old shell and a clone $z$ on a shell around $a$. The further terms are $0$ exactly if $z=y$ and $\abs{y-c_a}=r$. There is no push around $a$, because $a$ has only one link in $K$. If $a$ has no clones outside $K$, its center is free, and any point at distance $r$ from the clones $y$ of $a$ will do.

(c) follows from (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{room}]
Without the pull of $K$, the clones on a shell of $K$ belong to nobody, and the thing that they name has no other links. So the shell stands alone, and by Lemma~\ref{alone} its clones are the corners of a regular simplex with radius $l_n$ that can be anywhere. The rest of the network does not depend on where it is. So there is room if and only if some best layout of the rest passes the test with ``exactly $r$'' instead of ``at most $r$''. (A thing with one row always passes.)

\emph{From at most to exactly.} Let $x_i$ be the corners of a regular simplex with radius $l=l_n$ and $\abs{x_i-c_i}\le r$ for all $i$. Put $l'=l\sqrt{n/(n-1)}$. This is the side divided by $\sqrt2$, so there is a point $o$, above the center of the simplex in a new direction, from which the corners are $x_i=o+l'u_i$ with orthonormal vectors $u_i$. With $a_i=c_i-o$, the condition $\abs{x_i-c_i}\le r$ says that $u_i\cdot a_i\ge h_i$, where $h_i=(l'^2+\abs{a_i}^2-r^2)/(2l')$. Since $l'>l\ge r$, $h_i$ is positive. Take $n$ more directions $v_1,\dots,v_n$, orthogonal to each other and to everything so far, and let $u_i'=\cos z_i\,u_i+\sin z_i\,v_i$ with $\cos z_i=h_i/(u_i\cdot a_i)$, which is between $0$ and $1$. The $u_i'$ are again orthonormal, and $u_i'\cdot a_i=h_i$. So the points $o+l'u_i'$ are the corners of a regular simplex with radius $l$, and each has exactly the distance $r$ from $c_i$.

\emph{What follows.} The first bound is the triangle inequality. For the second, subtracting the mean does not make the root mean square of $n$ vectors larger. So the root mean square distances of the $c_i$ and of the $x_i$ from their means differ by at most that of the vectors $x_i-c_i$, which is at most $r$. Finally, the price is $0$ if and only if there is a layout in which the pulls of $K$ are $0$ and the rest is a best layout without the pull of $K$, that is, with $x_i=c_i$ for all links of $K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{several}]
Without the pull of $K$, a row of the table has one clone left outside $K$, so nothing pulls on this clone, and the center of the row is there. So the clones on both shells are held by nothing but the shell and the push. Lemma~\ref{alone} then holds for them as well, with the center where the other links of the thing hold it: a shell cannot have less energy than $F(n)$, and it can have $F(n)$ around any center. So the clones are the corners of regular simplices with the middles $c_S$ and $c_T$. (A single clone is at distance $R$.) Two corners of a regular simplex with $n$ corners and radius $l$ have the inner product $-l^2/(n-1)$, seen from the middle. So the mean of $m$ corners has the distance $l\sqrt{(n-m)/(m(n-1))}$ from the middle. If there is room, the clone on the shell of $S$ and the clone on the shell of $T$ are at distance $r$ for each of the $m$ rows. So the means of these $m$ clones on the two sides are at most $r$ apart, and the bound follows.
\end{proof}

\subsection*{Rows with three keys}

\begin{proof}[Proof of Proposition~\ref{rows}]
By \eqref{series}, $e$ is the minimum over $c$ of $\sum\frac{\kappa_i}2(\abs{c-c_i}-R)^2$. For $R=0$ the minimum is at the weighted mean of the $c_i$, and this gives the sum in (a).

(b) Suppose that $e$ is the sum of functions $F_{ij}(\abs{c_i-c_j})$. Put $c_4,\dots,c_n$ at the place of $c_1$. Then the terms with these indices are functions of $\abs{c_1-c_2}$, of $\abs{c_1-c_3}$ or constants, so we may take $n=3$, with other weights. If $c_1=c_2$ and $c_3$ is at distance $t\le2R$, there is a point at distance $R$ from all three, so $e=0$ and $F_{12}(0)+F_{13}(t)+F_{23}(t)=0$. The same holds for the other two pairs. So $F_{13}+F_{23}$, $F_{12}+F_{23}$ and $F_{12}+F_{13}$ are constant on $[0,2R]$, and so is each $F_{ij}$. At $t=0$ the sum of the three constants is $0$. So $e=0$ whenever all three distances are at most $2R$. But for a triangle with three sides of length $2R$ no point is at distance $R$ from all corners, because the circle through them has the radius $2R/\sqrt3$. So $e>0$, a contradiction. A row with two keys costs a function of the distance of its two things. So rows with two keys that name only the old things, without push between them, only give such sums.

(c) The row for the $i$-th thing costs at least $\frac{\kappa_i}2(\abs{c_H-c_i}-R)^2$ by \eqref{series}, and this is reached. The minimum of the sum over $c_H$ is $e$.
\end{proof}

\subsection*{Tables without prices}

\paragraph{Condition \eqref{radii} for our numbers.} The best radius $l=l_n$ satisfies
\[
20\,\Bigl(1-\frac1l\Bigr)=n\,b_n\,(vl^2+0.01)^{-3/2},\qquad v=\frac{2n}{n-1} .
\]
The left side grows with $l$ and the right side falls. For $n\ge12$ we have $nb_n=0.6$, so $l$ depends only on $v$ and grows as $v$ falls to $2$. The derivative of the left side minus the right side is at least $20/l^2$ by $l$, and it is $0.9\,l^2(vl^2+0.01)^{-5/2}$ by $v$. So the derivative of $l$ by $v$ is at most $\frac{0.045}{2^{5/2}\,l}<0.008$ in absolute value. The equation also gives $1\le l<1.011$. The step of $v$ from $n$ to $n+1$ is $\frac2{n(n-1)}$. So $l_{n+1}^2/l_n^2-1$ is at most $\frac{2\cdot0.008}{n(n-1)}\cdot2.02\le\frac{0.05}{n(n+1)}$, because $\frac{n+1}{n-1}\le\frac{13}{11}$. For $n<12$ it is positive and at most $\frac{0.3}{n(n+1)}$. These ten steps are computed, with fractions: bisect the interval $[1,2]$ sixty times and compare the squares of both sides. Since $\frac1{n(n+1)}=\frac1n-\frac1{n+1}$, multiplying the steps from $m$ to $n$ gives $l_n^2/l_m^2\le\exp\bigl(0.3(\frac1m-\frac1n)\bigr)\le1+\frac1m-\frac1n$.

\paragraph{Inequality \eqref{big} for our numbers.} Its left side is $\frac12vl^2$ for $n=N$. For $N\ge12$ this falls as $N$ grows, because $l^2+2vl\cdot\frac{dl}{dv}\ge1-0.04>0$, and for smaller $N$ it falls, too, by computation. Its limit is $l_\infty^2$, where $l_\infty$ solves the equation for $v=2$. So there is an $N$ if and only if $l_\infty^2<\frac{2m^2}{2m^2-1}\,l_m^2$. For $m\le20$ we computed this with fractions as above, and for the $m$ in question also the smallest $N$. For $m\ge21$ we have $2\le v\le2.1$, and there the derivative of the left side minus the right side by $l$ is at most $20.7$, so the derivative of $l$ by $v$ is at least $0.006$ in absolute value. So $l_\infty^2-l_m^2\ge\frac{4\cdot0.006}{m-1}$. This is more than $\frac{1.03}{2m^2-1}>\frac{l_m^2}{2m^2-1}$, so there is no $N$.

\begin{proof}[Proof of Theorem~\ref{keysthm}]
Without a conflict all clones of a row $r$ are in one place $y_r$, and by Lemma~\ref{alone} the rows of a shared thing are the corners of a regular simplex. So there is no conflict if and only if there are places with
\begin{equation}\label{places}
\abs{y_r-y_s}^2=2h_n,\qquad h_n=\frac n{n-1}\,l_n^2,
\end{equation}
for any two rows $r$ and $s$ that share a thing, where $n$ is the number of its rows. (A thing that only one row names is then put at distance $R$ from it.) If there is no conflict, no key has a price: the energy without the pull of a key is also at least the sum of $F(n)$ over all shells.

(a) Put $A=\frac{m+1}m\,l_m^2$, and look for places with $\abs{y_r}^2=A$ for all rows. Then $y_r\cdot y_s$ has to be $q_n=A-h_n$ if $r$ and $s$ share a thing with $n$ rows. Since no two rows agree on two keys, this asks for at most one number for every pair of rows. For all other pairs we choose $0$. Such places exist if the matrix with these entries is positive semidefinite. For every shared thing with $n$ rows take the matrix that has, on these rows, the entry $q_n$ off the diagonal and $d_n$ on the diagonal, and $0$ elsewhere, where $d_n=q_n$ if $q_n\ge0$ and $d_n=(n-1)\lvert q_n\rvert$ if $q_n<0$. In the first case it is $q_n$ times the matrix of ones, and in the second $\lvert q_n\rvert$ times ($n$ times the identity minus the matrix of ones). So it is positive semidefinite. The whole matrix is the sum of these matrices and of a diagonal matrix, which has for every row the entry $A$ minus the sum of $d_n$ over the things that it shares. A row shares at most $m+1$ things. So it is enough that every $d_n$ is at most $A/(m+1)=l_m^2/m$.
\begin{itemize}\setlength{\itemsep}{0pt}
\item For $n=m$ we have $q_m=\bigl(\frac{m+1}m-\frac m{m-1}\bigr)l_m^2=-\frac{l_m^2}{m(m-1)}$, so $d_m=\frac{l_m^2}m$.
\item If $n>m$ and $q_n\ge0$, then $d_n=A-h_n<A-l_n^2\le A-l_m^2=\frac{l_m^2}m$.
\item If $n>m$ and $q_n<0$, then $d_n=n\,l_n^2-(n-1)\frac{m+1}m\,l_m^2$. This is at most $\frac{l_m^2}m$ exactly if $l_n^2\le\bigl(1+\frac1m-\frac1n\bigr)l_m^2$, which is \eqref{radii}.
\end{itemize}

(b) \emph{The table.} Take an affine plane with $m+1$ points on every line. It has $m+2$ classes of parallel lines, any two points are on exactly one line, and every point is on exactly one line of each class. Take two parallel lines $X$ and $X'$ and two lines $Y$ and $Y'$ of another class. The rows are the points on these four lines, without the two points where $X$ meets $Y'$ and where $X'$ meets $Y$. The keys are the classes, and a row names, for each class, the line on which it lies. So any two rows agree on exactly one key. Each of the four lines has lost one point and keeps $m$. To every other line that has at least two rows we add rows that name only this line, until it has $N$ rows. (No line has more than four rows before that, one on each of the four lines, or two of them where two lines meet. And $N\ge4$, because \eqref{big} with $l_N\ge l_m$ gives $N>2m^2$.) Then no two rows agree on two keys, and every shared thing has $m$ or $N$ rows.

\emph{The conflict.} The rows in the plane form two groups: those on $X$ or $Y$, and those on $X'$ or $Y'$. Each group has $2m-1$ rows, because its two lines have one row in common. Suppose that there are places as in \eqref{places}. Let $z_r=1$ for the rows of the first group and $z_r=-1$ for those of the second. The $z_r$ add up to $0$, and so
\begin{equation}\label{negative}
\sum_{r<s}z_rz_s\abs{y_r-y_s}^2=-\Bigl\|\sum_rz_ry_r\Bigr\|^2\le0 .
\end{equation}
In words, the squared distances within the groups add up to at most as much as those between the groups. Within the groups there are $(2m-1)(2m-2)$ pairs. Of these, $4\cdot\frac{m(m-1)}2$ are on one of the four lines and have the squared distance $2h_m$. The others, and all $(2m-1)^2$ pairs between the groups, have $2h_N$. So
\[
2m(m-1)\,h_m\le\bigl[(2m-1)^2-(2m-1)(2m-2)+2m(m-1)\bigr]\,h_N=(2m^2-1)\,h_N .
\]
Since $(m-1)h_m=m\,l_m^2$, this contradicts \eqref{big}.

\emph{The prices.} Without the pull of a key, the shells of this key stand alone, and the rest is a table with $m+1$ keys that satisfies the assumptions of (a). So $\Eoff$ is the sum of $F(n)$ over all shells, and the price is the whole conflict.
\end{proof}

For $N=8$ and $m=2$ take \eqref{negative} with $z=\sqrt2$ for the row where $X$ and $Y$ meet, $-\sqrt2$ for the row where $X'$ and $Y'$ meet, and $\pm1$ for the other four. It asks for $4\sqrt2\,h_2\le(4+4\sqrt2)\,h_8$, that is, $h_8/h_2\ge2-\sqrt2>0.585$. With our numbers $h_8/h_2=0.577$.

\begin{proof}[Proof of Proposition~\ref{hang}]
Suppose that there is no conflict. Then each of the two things is in the middle of the rows that name it with this key. So the way from the one thing to the other is the mean of the ways within the pairs. The two rows of a pair are on a shell with $n'>n$ clones, so they are $e_{n'}<e_n$ apart. So the two things are less than $e_n$ apart. But they lie on one shell with $n$ clones, which asks for $e_n$, a contradiction.

In the example there is a conflict, with $n=2$ and $n'=N$. Without the pull of the kind, what is left is a table with two keys in which no two rows agree on both, and the shell of the kind stands alone. By Theorem~\ref{keysthm}(a) the energy is the sum of $F(n)$ over all shells. Without the pull of the film or of the actor, the links that are left have no cycle, and the shells can be put in place one after the other. So each of the three prices is the whole conflict.
\end{proof}

\section{Lower bounds for the energies}\label{bounds}

In enough dimensions the lowest energy is the minimum of a convex function of the matrix $X$ of inner products, by Lemma~\ref{convex}. Under every stretch and every push lies a straight line in the squared distance $q$. For $0<\tau<g/2$ and for $\omega>0$,
\[
\frac g2\bigl(\sqrt q-R\bigr)^2\ge\tau q-\frac{gR^2\tau}{g-2\tau},\qquad
\frac b{\sqrt{q+\sigma}}\ge3\Bigl(\frac b2\Bigr)^{2/3}\omega^{1/3}-\omega\sigma-\omega q .
\]
So for any choice of the numbers $\tau$ and $\omega$, one for each link and one for each pair on a shell, the energy is at least a constant plus $\operatorname{tr}(OX)$, where the matrix $O$ collects the pulls and the slopes of the lines. If $O$ has no negative eigenvalue, the constant is a lower bound for every layout in every dimension. We look for the best such bound with an interior-point method. Each of its steps belongs to a layout whose energy is a little above the bound, and the last one is brought to rest. We only use a bound if all eigenvalues of $O$ are above an estimate of the rounding error. Rows that name the same things and are not named themselves can take each other's place, and since the problem is convex, they can share their unknowns.

{\small\sloppy
}
\end{document}